\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage{amsmath,amssymb,amsthm,geometry,hyperref,multicol,fancyvrb}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{float}
\usepackage{needspace}
\usepackage[title]{appendix}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdftitle={A planar graph without four- or nine-cycles that is not three-colorable},pdfauthor={Peter Graham},pdfsubject={Computer-assisted graph coloring counterexample},pdfkeywords={planar graph, proper coloring, forbidden cycles}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\title{A planar graph without four- or nine-cycles\texorpdfstring{\\}{ }that is not three-colorable}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{First published October 20, 2026; revised November 23, 2026\\[2pt]
\small Zenodo archive (Lean development in \texttt{lean}, checkers in \texttt{checks},
data in \texttt{data}): \url{https://doi.org/10.5281/zenodo.23491270}}
\begin{document}
\maketitle
\begin{abstract}
We give an 82-vertex planar graph without cycles of length four or nine
that is not three-colorable. Steinberg conjectured in 1976 that planar
graphs without cycles of length four or five are three-colorable;
Cohen-Addad, Hebdige, Kr\'al', Li and Salgado disproved this, and their
graph contains a nine-cycle. Lu, Wang, Wang, Bu, Montassier and Raspaud
asked, as recorded by Kang, Jin and Wang, for which lengths from five to
nine every planar graph without cycles of that length or of length four
is three-colorable. Our graph answers the length-nine case negatively.
It is built from 27 complete graphs on four vertices by Ore
compositions, the edge-deletion and vertex-splitting operation of Dirac,
Haj\'os, Gallai and Ore. It is four-critical: every proper subgraph is
three-colorable. Its 136 edges attain Kostochka and Yancey's lower bound,
so no four-critical graph on 82 vertices has fewer edges. Lean checks planarity, the exclusion of four- and
nine-cycles, and non-three-colorability; criticality and the edge
minimum rest on the written proof.

This work has not yet been reviewed by experts. The proofs, the Lean formalization, the search code, the certificate checkers and the text were produced by AI models (from OpenAI and Anthropic), working under the author's direction.
\end{abstract}
\medskip

\section{Introduction}
All graphs in this paper are finite and simple. A proper three-coloring
is a map $f:V(G)\to\{0,1,2\}$ with $f(u)\ne f(v)$ for every edge $uv$.
A cycle is simple; it need not be induced. Thus forbidding a cycle of
length $k$, denoted $C_k$, forbids cycles with chords as well.

A graph is \emph{four-critical} if it has chromatic number four and
every proper subgraph is three-colorable.
An \emph{Ore composition} glues two graphs by deleting an edge $xy$ of
one and splitting a vertex $z$ of the other into two vertices identified
with $x$ and $y$; Section~\ref{sec:ore} gives the precise definition. A
graph obtained from copies of $K_4$ by Ore compositions is called a
\emph{four-Ore graph}~\cite[Section 1]{ky}.
For a graph $G$, write $\chi(G)$ for its chromatic number and $G-e$ for
the graph obtained by deleting edge $e$.

Steinberg conjectured in 1976 that every planar graph without $C_4$ or
$C_5$ is three-colorable; see Steinberg's account~\cite{steinbergoriginal} and the disproof~\cite[opening paragraph]{steinberg}.
Gr\"otzsch's theorem~\cite{grotzsch} gives three-colorability of planar
graphs without triangles; see the short proof in~\cite{kyfour}. For the
relaxation attributed to Erd\H{o}s in~\cite{kjw}, Borodin, Glebov,
Raspaud and Salavatipour prove three-colorability when cycles of lengths
four through seven are excluded~\cite{bgrs}; earlier bounds by Abbott
and Zhou, by Borodin, and by Sanders and Zhao are recorded
in~\cite[Section~1]{kjw}.

\begin{theorem}\label{thm:main}
There exists an 82-vertex planar four-Ore graph with 136 edges, without cycles of
length four or nine. Consequently it is four-critical and has the fewest
edges among all 82-vertex four-critical graphs.
\end{theorem}

The theorem answers the $i=9$ case of the question of Lu, Wang, Wang,
Bu, Montassier and Raspaud~\cite{lu}, as attributed and reproduced by
Kang, Jin and Wang~\cite[Section~1, Problem~1.2]{kjw}:
which $i\in\{5,6,7,8,9\}$ make every planar graph without $C_4$ or
$C_i$ properly three-colorable? Cohen-Addad, Hebdige, Kr\'al', Li and
Salgado's counterexample to Steinberg's conjecture answers $i=5$
negatively~\cite[Theorem 3]{steinberg}. We observe that the $G_1$
component in their Figure~1 contains the nine-cycle
$a,f,k,n,m,j,i,h,g,a$ in that paper's own labels. This component is
retained in the published construction~\cite[Lemma 2 and proof of
Theorem 3]{steinberg}; hence that graph does not settle the case $i=9$.
Kang, Jin, Liu and Wang described the cases $i\in\{6,7,8,9\}$ as
``still unsettled''~\cite[paragraph following Problem 1.2]{jklw}.
Theorem~\ref{thm:main} answers the case $i=9$ negatively; the cases
$i=6,7,8$ are not addressed here. On the positive side, Kang, Jin and
Wang prove three-colorability when $C_6$ is also
excluded~\cite[Theorem 1.4]{kjw}, and the $\{C_4,C_7,C_9\}$-free class is
three-colorable by Lu and coauthors~\cite{lu}, as also recorded
in~\cite[Section 1, paragraph following Problem 1.3]{kjw}.
Appendix~\ref{app:scope} collects list, DP and defective coloring results
for these classes.

Our contribution is an explicit graph for the $C_4,C_9$ question, built
by Ore composition and attaining Kostochka and Yancey's edge
bound~\cite[Theorem 3]{kybound}; see also~\cite{kyfour}.
An Ore composition of two non-three-colorable graphs is never
three-colorable (Lemma~\ref{lem:ore}), but it can create four- or
nine-cycles and destroy planarity. The difficulty is choosing the 26
identifications between planar pieces so that neither happens; the
earlier counterexample does not meet these restrictions. The proof
checks the resulting graph directly: Ore composition gives the short
proof of non-three-colorability, and a rotation system and exhaustive
cycle enumeration establish planarity and the cycle exclusions.
Section~\ref{sec:ore} illustrates the first composition and gives the
proof; the complete construction is printed in Appendix~\ref{app:ore}.
The proof also depends on the finite computations described in
Section~\ref{sec:checks}.

\section{Construction and proof}\label{sec:ore}
The graph $G$ has vertex set $\{0,\ldots,81\}$. This section builds $G$
by Ore composition, which proves non-three-colorability;
Sections~\ref{app:embedding} and~\ref{sec:cycles} prove planarity and the
cycle exclusions, and Section~\ref{sec:crit} completes the proof of
Theorem~\ref{thm:main}.

\Needspace{9\baselineskip}
For a graph $B$, $N_B(z)$ denotes the set of neighbors of vertex $z$.
We use the name Ore composition for the operation defined below.
Kostochka and Yancey trace it to Dirac~\cite{dirac}, Gallai~\cite{gallai},
Haj\'os~\cite{hajos} and Ore~\cite{ore}~\cite[Section~1]{ky}. Gallai
presents the corresponding criticality statement (2.7) as a theorem of
Dirac, and its special case (2.9) as Haj\'os's
construction~\cite[Section~2, (2.7)--(2.9)]{gallai}.

\begin{samepage}
Take vertex-disjoint graphs $A$ and $B$, an edge $xy$ of $A$, and a
vertex $z$ of $B$. Partition $N_B(z)$ into two nonempty disjoint sets
$N_x,N_y$. Delete $xy$ from $A$, replace $z$ in $B$ by two nonadjacent
vertices, and identify those vertices with $x,y$, respectively, assigning
neighbors $N_x$ to $x$ and $N_y$ to $y$. The resulting graph is an
\emph{Ore composition}, also called a Dirac--Haj\'os--Gallai--Ore (DHGO)
composition~\cite[Section 1]{ky}.
\end{samepage}

The key point is that a three-coloring of an Ore composition of two
non-three-colorable graphs would force the ends of the deleted edge to
have the same color: different colors would give a three-coloring of the
first graph. Their common color could then be assigned to the split
vertex of the second graph, giving another contradiction. Lemma~\ref{lem:ore}
makes this argument precise, so induction from $K_4$ proves
non-three-colorability. The cycle restrictions are established separately
for the resulting graph by the two complete enumerations in
Appendix~\ref{app:cycles}.

The construction is a binary tree with 27 leaves, each a copy of $K_4$,
and 26 internal nodes, each an Ore composition. The nodes are numbered
0 to 52, with root 52; write $J_t$ for the graph at node $t$. Node
numbers are distinct from vertex labels.
The first composition uses copies of $K_4$ on
$\{12,60,62,84\}$ and $\{13,61,63,85\}$. It deletes the edge $62\,84$,
splits vertex $85$, and assigns neighbor $63$ to $62$ and neighbors $13,61$
to $84$ (Figure~\ref{fig:ore-step}). The last
composition deletes edge $0\,7$ from $J_{28}$ and splits vertex 82 of
$J_{51}$: neighbors $2,3,4,5$ are attached to 0 and neighbors $8,9,10,11$
to 7. Its two operands are obtained from $J_4,J_{27}$ and $J_{47},J_{50}$,
respectively (Figure~\ref{fig:ore-tree}). Vertex labels 82 and above are
temporary: each such vertex is split at a later node, so none survives
at the root. Appendix~\ref{app:ore} lists every node, and
Figure~\ref{fig:graph} in Appendix~\ref{app:rotation} shows the full graph.

\begingroup
\setlength{\intextsep}{6pt}
\begin{figure}[H]
\centering
\begin{tikzpicture}[scale=.80,every node/.style={font=\small},
 orevertex/.style={circle,draw,fill=white,inner sep=1.5pt},
 orex/.style={orevertex,draw=red!70!black,very thick},
 orey/.style={orevertex,draw=blue!70!black,very thick}]
\node[orex] (ax) at (-2,0) {62};
\node[orey] (ay) at (0,0) {84};
\node[orevertex] (a12) at (-1,1.2) {12};
\node[orevertex] (a60) at (-1,-1.2) {60};
\draw[dashed] (ax)--(ay);
\draw (a12)--(a60) (a12)--(ax) (a60)--(ax)
      (a12)--(ay) (a60)--(ay);
\node at (-1,-1.9) {edge $62\,84$ deleted};
\node[orex] (bx) at (2.2,1.2) {$85_x$};
\node[orevertex] (b63) at (2.2,0) {63};
\node[orevertex] (b13) at (3.6,1.2) {13};
\node[orevertex] (b61) at (3.6,-1.2) {61};
\node[orey] (by) at (5,0) {$85_y$};
\draw (bx)--(b63) (b63)--(b13) (b63)--(b61)
      (b13)--(b61) (b13)--(by) (b61)--(by);
\node at (3.6,-1.9) {vertex 85 split};
\end{tikzpicture}
\caption{The first composition. Left: edge $62\,84$ is deleted (dashed).
Right: vertex 85 is split. Matching outline styles (red, blue) mark the identifications
$85_x=62$ and $85_y=84$.}
\label{fig:ore-step}
\end{figure}

\begin{figure}[H]
\centering
\begin{tikzpicture}[y=.7cm,every node/.style={draw,rounded corners,inner sep=3pt,font=\small}]
\node (root) at (0,0) {$G=J_{52}$};
\node (left) at (-2,-.85) {$J_{28}$};
\node (right) at (2,-.85) {$J_{51}$};
\node (ll) at (-3,-1.70) {$J_4$};
\node (lr) at (-1,-1.70) {$J_{27}$};
\node (rl) at (1,-1.70) {$J_{47}$};
\node (rr) at (3,-1.70) {$J_{50}$};
\draw (root)--(left) (root)--(right) (left)--(ll) (left)--(lr)
      (right)--(rl) (right)--(rr);
\end{tikzpicture}
\caption{The upper part of the Ore composition tree. At each fork the
left graph supplies the deleted edge and the right graph the split vertex.
The complete table in Appendix~\ref{app:ore} specifies all 26 compositions.}
\label{fig:ore-tree}
\end{figure}
\endgroup

\begin{samepage}
The following lemma gives the non-colorability property of Ore
composition in the form used here.

\begin{lemma}\label{lem:ore}
If neither $A$ nor $B$ is three-colorable, their Ore composition is not
three-colorable.
\end{lemma}
\begin{proof}
Suppose the composite has a proper three-coloring $f$. Restrict $f$ to
$V(A)$. If $f(x)\ne f(y)$, restoring the deleted edge $xy$ gives a
proper three-coloring of $A$, a contradiction. Hence $f(x)=f(y)$.
Restrict $f$ to $V(B)\setminus\{z\}$ and give $z$ this common color.
Every neighbor of $z$ belonged to $N_x$ or $N_y$, and therefore has a
color different from that common color. Edges not incident with $z$
are unchanged. This is a proper three-coloring of $B$, again a
contradiction.
\end{proof}
\end{samepage}

The graph $K_4$ is not three-colorable: four pairwise adjacent vertices
need four distinct colors. Inducting over this explicit tree with
Lemma~\ref{lem:ore} proves that $G$ is not three-colorable. Starting with 27 copies of
$K_4$, each composition reduces the sum of orders and the sum of sizes by one,
so the root has $27\cdot4-26=82$ vertices and
$27\cdot6-26=136$ edges.
The archived checker verifies that the root listed in
Appendix~\ref{app:decomposition} is exactly $G$;
Appendices~\ref{app:graph} and~\ref{app:ore} give its edges, rotation
and complete construction tree.

\subsection{Planarity}\label{app:embedding}
A rotation system specifies the cyclic order of the neighbors at each
vertex; the one used here is printed in Appendix~\ref{app:graph}. It
yields planarity by an orientable-surface argument.
Let $D=\{(u,v):uv\in E(G)\}$ be the darts. Write
$\rho_v(u)$ for the neighbor following $u$ in the cyclic order at $v$.
The face permutation is
\[
   \phi(u,v)=(v,\rho_v(u)),
\]
and $F$ denotes the set of its orbits.
The graph is connected, and the face permutation has 56 orbits.
To construct the embedding,
place an oriented disk at every vertex, attach an untwisted band for
each edge according to the cyclic orders, and cap each boundary walk
with a disk. The result is a connected closed orientable surface with
a cellular embedding of $G$. The boundary walks are precisely the
orbits of $\phi$, so its Euler characteristic is
\[
   |V|-|E|+|F|=82-136+56=2.
\]
By the classification of closed orientable surfaces this surface is the
sphere. Deleting a point outside the embedded graph gives a plane
embedding. This proves planarity.

\subsection{Cycle exclusion}\label{sec:cycles}
Two independent complete enumerations of simple cycles give the counts in
Appendix~\ref{app:cycles}. Both find no cycle of length four or nine.
The first enumeration grows every simple path from its smallest vertex
$s$, using only other vertices greater than $s$. It records a closure
to $s$ when the path has at least three vertices and its second vertex
is smaller than its last. Every undirected simple cycle has a unique
smallest vertex and exactly two orientations, exactly one of which meets
this last test. Thus each cycle is counted once.
Appendix~\ref{app:cycles} gives the second enumeration and the counts.

\Needspace{22\baselineskip}
\subsection{Criticality and the edge bound}\label{sec:crit}
Kostochka and Yancey record the classical observation that an Ore
composition of two $k$-critical graphs is $k$-critical when the second
graph is not $k$-critical after $z$ has been
split~\cite[Section~1]{ky}; Gallai's (2.7)\,b) requires instead that the
split graph be $(k-1)$-colorable~\cite[Section~2]{gallai}. Kostochka and
Yancey verify this hypothesis for compositions of $k$-extremal graphs
($k$-critical graphs attaining their edge bound) using that
bound~\cite[Theorem~4]{ky}, and conclude that every $k$-Ore graph is
$k$-extremal, hence $k$-critical~\cite[Section~1, paragraphs before
Theorem~6]{ky}. The proof below establishes the criticality of $G$
directly from the deletion colorings in Appendix~\ref{app:decomposition}.
The edge bound is Kostochka and Yancey's~\cite[Theorem~3]{kybound}: every
four-critical graph $H$ satisfies
$|E(H)|\geq\lceil(5|V(H)|-2)/3\rceil$. We now prove
Theorem~\ref{thm:main}.
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The verified construction tree shows that $G$ is a four-Ore graph.
Induction from $K_4$ using Lemma~\ref{lem:ore} proves that $G$ is not
three-colorable. The rotation system has 56 faces,
so $82-136+56=2$; the orientable-surface argument in
Section~\ref{app:embedding} proves planarity. The enumerations in
Section~\ref{sec:cycles} and Appendix~\ref{app:cycles} find no simple four- or nine-cycle.
For an edge $e$, use the coloring of $G-e$ specified in
Appendix~\ref{app:decomposition}. The two endpoints of
$e$ necessarily have equal colors, since otherwise this would color
$G$. Recoloring one endpoint with a fourth color yields a proper
four-coloring of $G$. Together with the preceding induction, this proves
$\chi(G)=4$. The graph has no isolated vertices. Any proper subgraph
omits some edge of $G$, even if it omits a vertex, and is therefore a
subgraph of some $G-e$. Restricting that deletion coloring proves its
three-colorability. Consequently $G$ is four-critical.
Finally $136=(5\cdot82-2)/3$, so Kostochka and Yancey's bound proves the
edge minimum at order 82.
\end{proof}

\section{Computational verification}\label{sec:checks}
The computations used above establish the face orbits of the rotation,
the cycle counts in Appendix~\ref{app:cycles}, the compositions in
Appendix~\ref{app:ore}, and a proper three-coloring of $G-e$ for every edge
$e$. Appendix~\ref{app:additional} gives two further non-colorability arguments:
exact elimination of coloring constraints and a clausal proof of
unsatisfiability.

The formal graph $G$ has vertex set $\{0,\ldots,81\}$ and adjacency given
by exactly the 136 unordered edges in Appendix~\ref{app:graph}.
The Lean theorem \texttt{Steinberg.planar\_counterexample} states the
following conjunction for this graph:
\[
\begin{gathered}
G\text{ has a crossing-free straight-line drawing with rational coordinates};\\
\text{every simple cycle of }G\text{ has length different from four and nine};\\
\text{there is no proper coloring }V(G)\longrightarrow\{0,1,2\}.
\end{gathered}
\]
The formal planarity predicate, \texttt{RationalPlanar}, requires an
injective assignment of rational coordinate pairs to the vertices, with a
vertex on an edge segment only at an endpoint and edge segments meeting
only at a shared endpoint. Segments are closed real affine segments
between those rational points. The proof checks the existing drawing's
six-decimal coordinates as exact rationals. Mathlib's simple closed walks
and proper colorings supply the other two predicates; their conventions
agree with the introduction, including cycles with chords. This proves
the planar counterexample to the length-nine question directly from
these definitions.

The formal theorem has no hypotheses and is checked by Lean's kernel
using only the standard axioms \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}, without compiled-code evaluation. A second
theorem, also with no hypotheses,
\texttt{Steinberg.counterexample}, proves the same cycle and coloring
assertions with the spherical rotation predicate in place of
\texttt{RationalPlanar}. Build commands and versions are in the accompanying
\href{https://raw.githubusercontent.com/6/clank-lab/main/results/steinberg-c4-c9/checks/README.md}{checking notes}.
Appendix~\ref{sec:replay} describes the formal non-colorability argument.
The remaining assertions of Theorem~\ref{thm:main}---Ore membership,
criticality and the edge minimum---use the written arguments in
Section~\ref{sec:ore}; the last uses Kostochka and Yancey's theorem.
The Ore construction, deletion colorings and other cycle counts also
have independent executable checks. The mathematical data and checking
programs are archived at \url{https://doi.org/10.5281/zenodo.23491270},
the archive's concept record, which resolves to its latest version.

\clearpage\begin{appendices}
\section{The embedding certificate}\label{app:rotation}
Appendix~\ref{app:graph} gives the edge list and cyclic neighbor orders.
A checker verifies that the graph is simple and connected and that each
vertex's cyclic order lists exactly its neighbors, then traces the face
permutation of Section~\ref{app:embedding} and finds 56 orbits.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.0011875\linewidth,y=.0011875\linewidth]
\node[anchor=south west,inner sep=0] at (0,0)
  {\includegraphics[width=0.95\linewidth]{graph.pdf}};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (770.000000,400.000000) {0};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (738.011650,249.507310) {1};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (644.838345,540.380943) {2};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (738.011650,550.492690) {3};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (566.452283,453.751503) {4};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (604.282287,480.790146) {5};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (478.054355,383.409020) {6};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (38.085240,476.927440) {7};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (237.660169,488.308987) {8};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (211.832965,522.038270) {9};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (100.663710,617.480450) {10};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (188.386138,588.355972) {11};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (266.422789,444.983980) {12};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (259.674517,413.235905) {13};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (38.085240,323.072560) {14};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (130.069798,313.999464) {15};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (215.776680,385.355380) {16};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (178.463421,365.047041) {17};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (553.760767,243.105403) {18};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (530.198937,283.193281) {19};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (647.578470,125.036350) {20};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (566.572892,172.170875) {21};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (514.336290,751.891090) {22};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (588.824019,617.478098) {23};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (647.578470,674.963650) {24};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (423.527585,637.330284) {25};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (361.324640,767.973140) {26};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (464.989263,511.156791) {27};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (501.092840,477.570816) {28};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (538.922844,504.609458) {29};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (348.759221,523.373067) {30};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (413.677878,560.117998) {31};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (640.571853,587.710324) {32};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (665.893145,598.976541) {33};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (554.483446,471.723780) {34};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (567.093448,480.736660) {35};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (304.233165,498.261622) {36};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (278.405961,531.990904) {37};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (450.486762,593.018397) {38};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (386.829553,599.709038) {39};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (254.261245,503.278437) {40};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (245.652177,514.521531) {41};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (215.000000,720.429250) {42};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (259.205886,652.122282) {43};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (180.931283,649.947938) {44};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (202.919336,633.709364) {45};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (448.376111,576.472907) {46};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (384.718902,583.163548) {47};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (428.337354,588.305012) {48};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (407.118285,590.535225) {49};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (414.159073,272.019732) {50};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (484.363787,247.929493) {51};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (460.801956,288.017371) {52};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (347.369490,248.161706) {53};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (303.008850,308.134671) {54};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (361.324640,32.026860) {55};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (514.336290,48.108910) {56};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (484.043091,124.522250) {57};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (215.000000,79.570750) {58};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (324.962604,173.618580) {59};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (360.701885,424.944319) {60};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (353.953613,393.196244) {61};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (304.798112,425.766223) {62};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (302.548688,415.183531) {63};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (519.808833,258.280341) {64};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (511.954890,271.642967) {65};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (561.974516,110.077377) {66};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (543.424720,130.668688) {67};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (100.663710,182.519550) {68};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (168.830731,226.941079) {69};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (372.415771,219.107707) {70};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (311.540681,238.887247) {71};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (98.207686,260.764452) {72};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (124.899616,266.655857) {73};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (272.546025,349.185501) {74};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (235.232766,328.877162) {75};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (224.853890,364.927842) {76};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (212.416137,358.158396) {77};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (367.614295,203.134180) {78};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (306.739206,222.913720) {79};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (349.296906,216.449052) {80};
\node[font=\fontsize{5}{5}\selectfont,fill=white,inner sep=.15pt] at (329.005210,223.042232) {81};
\end{tikzpicture}
\caption{The counterexample, with vertex numbers from the accompanying
\href{https://raw.githubusercontent.com/6/clank-lab/main/results/steinberg-c4-c9/data/graph.svg}{SVG drawing}.
The drawing was generated from, and checked against, the edge and rotation
data in Appendix~\ref{app:graph}; its rational coordinates are also checked in Lean.}
\label{fig:graph}
\end{figure}

\paragraph{Drawing.} The figure is obtained by applying Tutte's barycentric
method to the triangulation obtained by adding a new vertex inside each
bounded face that is not a triangle, joined to the face's boundary
vertices, and then omitting the added vertices and edges. For background see Tutte's
``How to Draw a Graph''~\cite{tutte}. The finite-decimal coordinates are exact
rationals, checked in Lean as described in Section~\ref{sec:checks}.

\section{Excluding cycles}\label{app:cycles}
An independent enumeration checks the cycle counts used in
Section~\ref{sec:cycles}, counting undirected simple cycles without multiplicity.
The second enumeration instead chooses an edge $(s,t)$ with $s<t$, and
enumerates simple $s$--$t$ paths avoiding that edge, with all other vertices
greater than $s$. Closing by $ts$ gives a simple cycle. A cycle whose
smallest vertex is $s$ is found twice, once for each of its two edges at
$s$; division by two gives the count. Each raw count is even. Both enumerations run through length 14 and
return the same table:
\begin{center}\small
\begin{tabular}{c|rrrrrrrrrrrr}
length&3&4&5&6&7&8&9&10&11&12&13&14\\\hline
count&27&0&22&55&44&11&0&0&64&320&832&1824
\end{tabular}
\end{center}
In particular there is no $C_4$, $C_9$ or $C_{10}$.

\section{The construction and deletion colorings}\label{app:decomposition}
The construction table identifies the graph used in the Ore induction,
and the deletion colorings certify its criticality.
The tree printed in Appendix~\ref{app:ore} has 27 leaves and 26 internal
nodes. Each leaf gives four distinct vertices and all six edges of a
$K_4$. Every internal node gives two earlier, disjoint operands, an edge
$xy$ of the first, a vertex $z$ of the second, and two nonempty sets
$N_x,N_y$ partitioning $N_B(z)$. Applying the operation in
Section~\ref{sec:ore} at each node gives the root graph. Every non-root
node occurs as an operand exactly once. At the root the vertex labels
are $0,\ldots,81$ and the edges are exactly those in Appendix~\ref{app:graph},
with the identity correspondence on vertices.

For each of the 136 edges $e$, the
\href{https://raw.githubusercontent.com/6/clank-lab/main/results/steinberg-c4-c9/data/deletion-colorings.json}{accompanying deletion-coloring data}
gives a vector
$(c_0,\ldots,c_{81})\in\{0,1,2\}^{82}$ whose coordinates differ across
every edge other than $e$. These are the deletion colorings used in the
proof of Theorem~\ref{thm:main}; the checking notes specify their location
and verification.
\subsection{Edge count and other cycle lengths}
The tree proves that $G$ is a four-Ore graph.
The edge bound of Section~\ref{sec:crit} is also stated as Theorem~4
in~\cite{ky}, and the edge count of four-Ore graphs is discussed in
Kostochka and Yancey's Section~1~\cite{ky}.
Kostochka and Yancey's equality characterization identifies the extremal
graphs as the four-Ore graphs \cite[Theorem~6]{ky}. The edge minimum here
follows from the composition count and their lower bound, rather than
being a separate new bound.
The cycle table also gives the exclusion of $C_{10}$ and the presence of
$C_5,C_6,C_7,C_8$.

\clearpage
\section{Two additional checks of non-colorability}\label{app:additional}
These checks establish non-colorability independently of the Ore induction.

\subsection{Exact constraint elimination}
A relation's \emph{scope} is the set of vertices whose colors it specifies.
The \emph{interaction graph} joins two remaining vertices when they occur
in the scope of a common relation.

For each edge $uv$ start with the relation
$R_{uv}=\{(a,b)\in\{0,1,2\}^2:a\ne b\}$.
Maintain a conjunction of relations on the remaining vertices. To
eliminate $v$, collect all relations mentioning it, let $S$ be the union
of their scopes minus $v$, and replace them by the relation
\[
 R_S=\{a\in\{0,1,2\}^S:
          \exists c\in\{0,1,2\}\;
          \bigwedge_{R\text{ mentioning }v}R(a,v=c)\}.
\]
All other relations remain. The new conjunction is exactly the
existential projection of the old one. Induction on eliminations shows
that satisfiability is preserved. An empty relation proves that no
coloring exists; a nonempty relation on the empty scope is a tautology
and may be discarded.

Each elimination enumerates all $3^{|S|}$ assignments and all three
values of $c$. A vertex of minimum degree in the current interaction
graph is chosen, breaking ties by vertex label. This choice affects cost,
not correctness. For this graph an empty relation is reached; the largest
remaining scope $S$ has size three.

\subsection{Exact graph-to-CNF reduction and symmetry}
The coloring constraints form a conjunction of clauses, or conjunctive
normal form (CNF).
Independently introduce Boolean variables $x_{v,c}$, numbered $3v+c+1$,
for $0\leq v<82$ and $c\in\{0,1,2\}$. The generator adds the clauses
\begin{align*}
 &x_{v,0}\lor x_{v,1}\lor x_{v,2}&&\text{for each }v,\\
 &\neg x_{v,a}\lor\neg x_{v,b}&&\text{for each }v\text{ and }0\leq a<b<3,\\
 &\neg x_{u,c}\lor\neg x_{v,c}&&\text{for each }uv\in E(G)\text{ and }c.
\end{align*}
The first two lines specify exactly one color at each vertex, and the
third specifies distinct colors across every edge. Assigning the unique
true color is therefore a bijection between satisfying assignments of
these clauses and proper three-colorings of $G$.

The lexicographically first triangle is $(0,1,6)$. The generator also
adds $x_{0,0}$, $x_{1,1}$ and $x_{6,2}$, that is, unit clauses $1$, $5$
and $21$. Every proper coloring gives distinct colors to this triangle.
There is a permutation of the three color names taking them, in this
order, to $0,1,2$; the other clauses are invariant under this permutation.
Adding these units thus preserves satisfiability.

The resulting formula has a clausal proof ending with the empty clause,
generated with CaDiCaL~\cite{cadical} and checked by DRAT-trim~\cite{drat}.
Each clause addition satisfies a checked redundancy condition preserving
satisfiability; a clause deletion weakens the formula. The final empty
clause therefore proves unsatisfiability. Together with the color-permutation
argument and the exact reduction above, this proves that $G$ has no proper
three-coloring. The formula and proof, their sizes and the checking commands
are given in the checking notes.

\section{Formal verification}\label{sec:replay}
The formal proof certifies non-three-colorability by deducing a
contradiction from the coloring clauses. Lean checks its own clausal
refutation of the coloring formula, in which every added clause follows
by reverse unit propagation (RUP); this certificate is separate from the
DRAT proof of Appendix~\ref{app:additional}, which Lean does not check.
Its coloring formula has the
edge and vertex clauses of Appendix~\ref{app:additional}, without units
that prescribe a color for an individual vertex. The formal
reduction proves that a proper coloring would satisfy this formula.
Equality of the formula produced by the reduction with the certificate's
input is proved in Lean.

Unit propagation assigns the only remaining literal of a clause when
all its other literals are false. Clause additions are justified by
reverse unit propagation: assuming
the negation of a proposed clause, unit propagation in previously justified
clauses yields a contradiction. The formal proof establishes this
implication and applies it to every addition. Hints specify the clauses
used in these deductions. Deletion instructions leave earlier clauses
available; every such clause remains entailed by the original input.
The final empty clause proves unsatisfiability of that input.
The checker uses no general RAT steps. It does not check deletions; this
is sound because every retained clause is entailed.
The executable DRAT-trim check instead reads the symmetry-breaking
formula and its text DRAT proof described above.

The use of hints follows Cruz-Filipe, Heule, Hunt, Kaufmann and
Schneider-Kamp~\cite[abstract]{lrat}, whose format extends DRAT, a
clausal proof format allowing clause additions and deletions,
``with hints that facilitate a simple and fast validation algorithm.''
The checking notes give the exact certificate formats and formal theorem
names.

\clearpage
\section{Explicit graph and rotation}\label{app:graph}
The graph list gives every edge, and the rotation gives every neighbor
in cyclic order. Together they specify the labeled graph and its embedding.
\subsection*{Graph}
\begin{multicols}{3}\footnotesize
\begin{Verbatim}
# planar graph, no cycles of length 4 or 9, not 3-colourable
82 136
0 1
0 2
0 3
0 4
0 5
0 6
1 6
1 18
1 19
1 20
1 21
2 23
2 32
3 24
3 33
4 28
4 34
5 29
5 35
6 60
6 61
7 8
7 9
7 10
7 11
7 12
7 13
7 14
7 15
7 16
7 17
8 36
8 40
9 37
9 41
10 42
10 44
11 43
11 45
12 60
12 62
13 61
13 63
14 68
14 72
15 69
15 73
16 74
16 76
17 75
17 77
18 51
18 64
19 52
19 65
20 56
20 66
21 57
21 67
22 23
22 24
22 25
22 26
23 32
24 33
25 26
25 38
25 39
26 42
26 43
27 28
27 29
27 30
27 31
28 34
29 35
30 31
30 36
30 37
31 46
31 47
32 33
34 35
36 40
37 41
38 46
38 48
39 47
39 49
40 41
42 44
43 45
44 45
46 48
47 49
48 49
50 51
50 52
50 53
50 54
51 64
52 65
53 54
53 70
53 71
54 74
54 75
55 56
55 57
55 58
55 59
56 66
57 67
58 59
58 68
58 69
59 78
59 79
60 62
61 63
62 63
64 65
66 67
68 72
69 73
70 78
70 80
71 79
71 81
72 73
74 76
75 77
76 77
78 80
79 81
80 81
\end{Verbatim}
\end{multicols}
\clearpage
\subsection*{Rotation}
\begin{multicols}{2}\footnotesize
\begin{Verbatim}
# combinatorial embedding: vertex followed by its neighbours in cyclic order
0: 1 3 2 5 4 6
1: 0 6 19 18 21 20
2: 23 0 32
3: 33 0 24
4: 28 0 34
5: 35 0 29
6: 1 0 60 61
7: 12 8 9 11 10 14 15 17 16 13
8: 7 36 40
9: 37 7 41
10: 42 7 44
11: 45 7 43
12: 60 7 62
13: 7 61 63
14: 7 68 72
15: 69 7 73
16: 74 7 76
17: 77 7 75
18: 51 1 64
19: 65 1 52
20: 56 1 66
21: 67 1 57
22: 25 23 24 26
23: 22 2 32
24: 3 22 33
25: 38 22 26 39
26: 22 42 43 25
27: 30 28 29 31
28: 27 4 34
29: 5 27 35
30: 36 27 31 37
31: 27 46 47 30
32: 2 33 23
33: 32 3 24
34: 4 35 28
35: 34 5 29
36: 8 30 40
37: 30 9 41
38: 46 25 48
39: 25 47 49
40: 41 8 36
41: 9 40 37
42: 26 10 44
43: 11 26 45
44: 10 45 42
45: 44 11 43
46: 31 38 48
47: 39 31 49
48: 49 46 38
49: 47 48 39
50: 53 51 52 54
51: 50 18 64
52: 19 50 65
53: 70 50 54 71
54: 50 74 75 53
55: 58 56 57 59
56: 55 20 66
57: 21 55 67
58: 68 55 59 69
59: 55 78 79 58
60: 6 12 62
61: 13 6 63
62: 63 60 12
63: 61 62 13
64: 18 65 51
65: 64 19 52
66: 20 67 56
67: 66 21 57
68: 14 58 72
69: 58 15 73
70: 78 53 80
71: 53 79 81
72: 73 14 68
73: 15 72 69
74: 54 16 76
75: 17 54 77
76: 16 77 74
77: 76 17 75
78: 59 70 80
79: 71 59 81
80: 81 78 70
81: 79 80 71
\end{Verbatim}
\end{multicols}
\clearpage
\section{The explicit Ore tree}\label{app:ore}
Each leaf row specifies the four vertices of a complete graph. Each
internal row specifies the two operand indices, then $x,y,z,N_x,N_y$
in the notation of Section~\ref{sec:ore}. Operands are disjoint at every
composition. The root graph is $G$, with the identity correspondence on
$0,\ldots,81$.
\begin{center}\small
\begin{tabular}{r|l}
node & vertices of $K_4$\\\hline
0 & $0,1,6,7$\\
1 & $12,60,62,84$\\
2 & $13,61,63,85$\\
5 & $50,53,54,83$\\
6 & $16,74,76,89$\\
7 & $17,75,77,90$\\
10 & $55,58,59,88$\\
11 & $14,68,72,92$\\
12 & $15,69,73,93$\\
15 & $20,56,66,91$\\
16 & $21,57,67,94$\\
20 & $70,78,80,87$\\
21 & $71,79,81,95$\\
24 & $18,51,64,86$\\
25 & $19,52,65,96$\\
29 & $22,25,26,82$\\
30 & $10,42,44,100$\\
31 & $11,43,45,101$\\
34 & $27,30,31,99$\\
35 & $8,36,40,103$\\
36 & $9,37,41,104$\\
39 & $4,28,34,102$\\
40 & $5,29,35,105$\\
44 & $38,46,48,98$\\
45 & $39,47,49,106$\\
48 & $2,23,32,97$\\
49 & $3,24,33,107$\\
\end{tabular}
\end{center}
\begin{center}\scriptsize
\begin{tabular}{r|rr|rr|r|l|l}
node & $A$ & $B$ & $x$ & $y$ & $z$ & $N_x$ & $N_y$\\\hline
3 & 1 & 2 & 62 & 84 & 85 & $63$ & $13,61$\\
4 & 0 & 3 & 6 & 7 & 84 & $60,61$ & $12,13$\\
8 & 6 & 7 & 76 & 89 & 90 & $77$ & $17,75$\\
9 & 5 & 8 & 54 & 83 & 89 & $74,75$ & $16,17$\\
13 & 11 & 12 & 72 & 92 & 93 & $73$ & $15,69$\\
14 & 10 & 13 & 58 & 88 & 92 & $68,69$ & $14,15$\\
17 & 15 & 16 & 66 & 91 & 94 & $67$ & $21,57$\\
18 & 14 & 17 & 55 & 88 & 91 & $56,57$ & $20,21$\\
19 & 9 & 18 & 53 & 83 & 88 & $59$ & $14,15,20,21$\\
22 & 20 & 21 & 80 & 87 & 95 & $81$ & $71,79$\\
23 & 19 & 22 & 53 & 59 & 87 & $70,71$ & $78,79$\\
26 & 24 & 25 & 64 & 86 & 96 & $65$ & $19,52$\\
27 & 23 & 26 & 50 & 83 & 86 & $51,52$ & $18,19$\\
28 & 4 & 27 & 1 & 7 & 83 & $18,19,20,21$ & $14,15,16,17$\\
32 & 30 & 31 & 44 & 100 & 101 & $45$ & $11,43$\\
33 & 29 & 32 & 26 & 82 & 100 & $42,43$ & $10,11$\\
37 & 35 & 36 & 40 & 103 & 104 & $41$ & $9,37$\\
38 & 34 & 37 & 30 & 99 & 103 & $36,37$ & $8,9$\\
41 & 39 & 40 & 34 & 102 & 105 & $35$ & $5,29$\\
42 & 38 & 41 & 27 & 99 & 102 & $28,29$ & $4,5$\\
43 & 33 & 42 & 25 & 82 & 99 & $31$ & $4,5,8,9$\\
46 & 44 & 45 & 48 & 98 & 106 & $49$ & $39,47$\\
47 & 43 & 46 & 25 & 31 & 98 & $38,39$ & $46,47$\\
50 & 48 & 49 & 32 & 97 & 107 & $33$ & $3,24$\\
51 & 47 & 50 & 22 & 82 & 97 & $23,24$ & $2,3$\\
52 & 28 & 51 & 0 & 7 & 82 & $2,3,4,5$ & $8,9,10,11$\\
\end{tabular}
\end{center}

\section{Related coloring results}\label{app:scope}
DP-coloring is correspondence coloring, introduced by Dvo\v{r}\'ak and
Postle~\cite{dvorakpostle}; see also~\cite[Section 1]{kjz}.
Kang, Jin and Zhu prove DP-3-colorability of the $\{C_4,C_7,C_9\}$-free
class of planar graphs~\cite[Theorem 1.1]{kjz}. Their Corollary 1.2 states
that these graphs are ``3-choosable (and hence 3-colorable)''~\cite{kjz}.

Liu, Loeb, Rolek, Yin and Yu prove that planar graphs without cycles of
lengths $4,a,b,9$, for distinct $a,b\in\{6,7,8\}$, are
DP-3-colorable~\cite[Theorem 1.3]{llryy}. This extends the
three-choosability results of Wang, Lu and Chen~\cite{wangluchen},
Shen and Wang~\cite{shenwang}, and Wang, Wu and Shen~\cite{wangwushen},
which are summarized in~\cite[Theorem 1.2]{llryy}. These results impose two
additional cycle exclusions beyond the pair considered here.

Defective colorings are a different notion: in a
$(d_1,d_2,d_3)$-coloring, color class $j$ induces a graph of maximum
degree at most $d_j$.
Related work includes Kang, Jin, Liu and Wang on $(1,0,0)$-colorability~\cite[Theorem 1.4]{jklw}.
For the four-and-nine pair, Dai, Wang and Xu prove that ``Every planar
graph without cycles of length 4 or 9 is $(1,1,0)$-colorable''~\cite{dai},
while Chen, Dai, Nie, Wang and Yu prove $(2,0,0)$-colorability
\cite[Theorem~1.4]{nie}. Xiao and Huang prove weak DP-$(\mathcal F_2,\mathcal F_2,
\mathcal F_0)$-colorability \cite[Corollary~1.2]{xiao}, where $\mathcal F_d$
is the class of forests of maximum degree at most $d$. These conclusions
allow defects or impose forest conditions, unlike proper three-colorability.
For further bibliographic context see Ang and Leo~\cite{ang}, Bu, Wang
and Wang~\cite{survey}, and Li, Niu and Tian~\cite{bordeaux}.
\end{appendices}

\section*{Acknowledgments}
Kostochka and Yancey describe the construction as ``found in Dirac's
paper'' and ``used by Gallai \ldots{} and Haj\'os'', and say that Ore
``used it for a composition of complete graphs''~\cite[Section 1]{ky}. The sharp edge bound is
Kostochka and Yancey's~\cite[Theorem 3]{kybound}, also reproduced as
Theorem 4 in~\cite{ky}.
We acknowledge the researchers cited above for posing and developing
the forbidden-cycle questions, and Cohen-Addad and coauthors for their
disproof of Steinberg's conjecture. The formalization uses
\href{https://github.com/leanprover/lean4}{Lean 4 and its standard library}
and \href{https://github.com/leanprover-community/mathlib4}{Mathlib},
developed by their contributors~\cite{leanfour,mathlib}. The SAT certificate was generated with CaDiCaL~\cite{cadical}
and checked with Wetzler, Heule and Hunt's DRAT-trim~\cite{drat}.

\end{document}